\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.65in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite local complexity and periodic translational tilings of the plane},
  pdfauthor={Shiwei Chen}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\ee}[1]{\mathrm e^{-2\pi\mathrm i #1}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spanR}{span_{\R}}
\DeclareMathOperator{\Frac}{Frac}

\title[Finite local complexity and periodic tilings]{Finite local complexity and periodic\\
translational tilings of the plane}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 18, 2026}

\begin{document}
\begin{abstract}
A bounded measurable set of positive area admits a translational tiling of
the plane with finite local complexity if and only if it admits a tiling
invariant under a full-rank lattice. We obtain an integral annihilator of
the translation set by cutting the tile against an auxiliary partition
into rectangles. In a minimal hull the resulting difference operators
give either a period or finitely many cosets of one lattice. In the latter
case partial Fourier series allow all the cosets to be treated together,
with their real offsets fixed. We also prove periodic existence when the
tile projects essentially onto an interval and the projected translation
set has finite local complexity. This includes any finite run of adjacent
unit columns with arbitrary bounded measurable sections, whenever it tiles.
For columns with gaps we give a sufficient condition on the section lengths.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $\Omega\subset\R^2$ be bounded and Lebesgue measurable, with
$|\Omega|>0$. Write $F=\ind_\Omega$ and $\mu_A=\sum_{a\in A}\delta_a$.
A \emph{tiling} throughout this paper is a level-one tiling by translations,
\begin{equation}\label{tiling}
                 F*\mu_A=1\quad\text{almost everywhere in }\R^2.
\end{equation}
We call $A$ a complement of $\Omega$. The tiling has \emph{finite local
complexity} (FLC) if $(A-A)\cap K$ is finite for every compact $K$.
It is \emph{fully periodic} if $A+L=A$ for a full-rank lattice $L$.
Equivalently, $A$ is a finite union of cosets of a single such lattice.

\begin{mainthm}\label{thm:A}
For every bounded measurable set $\Omega\subset\R^2$ of positive area
the following assertions are equivalent.
\begin{enumerate}
\item There exists an FLC tiling by $\Omega$.
\item There exists a fully periodic tiling by $\Omega$.
\end{enumerate}
\end{mainthm}

Thus the planar part of Greenfeld and Tao's Question~10.2
\cite{GTcounter} reduces to asking whether every translational tile of
the plane admits at least one FLC tiling. This last question remains open.
Theorem~\ref{thm:A} imposes no condition on the boundary, the connectedness
or the arithmetic of the tile. In particular, existence of a complement
contained in finitely many cosets of one lattice suffices, with no
commensurability assumption on the offsets. The complement in (2) may have to be
sought outside the translation hull of the complement in (1).

For example, tile the plane by unit squares with centers
$(n,m+\epsilon_n/2)$, $n,m\in\Z$, where
$\epsilon_n=\lfloor(n+1)\alpha\rfloor-\lfloor n\alpha\rfloor$
and $0<\alpha<1$ is irrational. There are just two offsets from $\Z^2$.
Every block of length $N$ contains $N\alpha+O(1)$ ones, uniformly in
the block. The same estimate holds in every shift limit of the sequence.
A horizontal component of a period would have to be integral, and
doubling that period would give a nonzero period of the sequence if
the horizontal component were nonzero. This contradicts the irrational
frequency. The hull consists of translates of tilings from such shift
limits, by reducing the translations modulo unit steps in each coordinate
and passing to a subsequence. Yet $\Z^2$ itself is a complement of the
square.

\subsection{Earlier results}
Lagarias and Wang \cite{LW} formulated the Euclidean periodic tiling
conjecture and proved periodicity and rationality results on the line
for bounded regions with null boundary. For bounded measurable tiles
on the line see also Kolountzakis and Wang \cite{KW}. In the plane,
Kenyon's work on rigidity gives periodic existence for topological disks
in the geometric tiling setting \cite[Corollary~5]{Kenyon}. The erratum
\cite{KenyonErr} corrects the polygonalization argument and retains
this corollary.

For a finite tile in $\Z^2$, Bhattacharya \cite{Bh} proved periodic
existence. Greenfeld and Tao \cite[Theorems~1.3(i) and~1.5]{GTdiscrete} gave a quantitative
bound and proved that every such tiling is a finite disjoint union of
sets each having a nonzero period. Their later theorem
\cite[Theorem~1.9]{GTvariants} gives a periodic binary solution of
$f*b=g$ on $\Z^2$ whenever there is a binary solution, for a finitely
supported integer kernel $f$ and a periodic integer function $g$.
In high dimensions Greenfeld and Tao \cite{GTcounter} disproved the
conjecture. The construction in \cite{ThreeDim} gives counterexamples
in $\Z^3$ and $\R^3$.

De Dios Pont, Greb\'{\i}k, Greenfeld and Madrid proved periodic existence
for rational polygonal sets \cite{Rational}. For axis-parallel polygonal
sets they proved that every FLC tiling is weakly periodic and yields a
fully periodic tiling \cite[Theorem~1.1]{Axis}. They also obtained a
tiling by a finite union of translated lattices with a common nonzero
period under the sole assumption of tileability in that class
\cite[Theorems~1.3 and~12.2]{Axis}. See also \cite[Remark~1.3]{Axis}
for the extent of the rational-slope generalization.
Theorem~\ref{thm:A} extends the \emph{existence} conclusion of their
FLC theorem to measurable tiles. We do not assert weak periodicity of
the original FLC complement.

\subsection{The two reductions}
The hull of $A$ is the closure of its translates for local convergence
of point sets. A hull is minimal if it has no smaller nonempty closed
translation-invariant subset. A member of a minimal hull is called
minimal.

\begin{mainthm}\label{thm:B}
Let $A_0$ be an FLC complement of $\Omega$. Every minimal member $A$
of its hull is a complement of $\Omega$ and satisfies at least one of
the following conditions.
\begin{enumerate}
\item $A$ has a nonzero period.
\item $A$ is contained in finitely many cosets of one full-rank lattice.
\end{enumerate}
\end{mainthm}

The difference between containment in Theorem~\ref{thm:B} and equality
in Theorem~\ref{thm:A} is substantial. On the cosets one has a tuple
of indicator functions. A single point in the plane can be covered from
several of the cosets, and the choice of one indicator restricts all
the others. Applying a scalar periodicity theorem to each indicator
separately would lose this condition.

The first reduction begins in Section~\ref{sec:cut}. We differentiate
an auxiliary partition, whose boundary is rectangular even when the
tile has empty interior. Linear algebra over a field of fractions
transfers the resulting corner identities to an annihilator of $\mu_A$.
A dilation argument and the geometry of two nonparallel progressions
then give Theorem~\ref{thm:B} in Section~\ref{sec:hull}.

The second reduction concerns the tuple on the cosets. We adapt the
normal form and rational approximation of Greenfeld and Tao
\cite[Sections~7--9]{GTvariants}. Between these two steps lies a
constraint specific to tiling by a single measurable set. In any one
period direction, a Fourier coefficient of the covering equation has
the \emph{same} transverse kernel for every coset. This gives rational
spaces of changes to individual rows that preserve coverage. The
argument in Sections~\ref{sec:normal}--\ref{sec:round} changes only
auxiliary functions, leaving the tile and all coset offsets fixed.

Sections~\ref{sec:period}--\ref{sec:gaps} study projections, including
tilings of infinite local complexity. Theorem~\ref{thm:C} gives a
component decomposition in the presence of one period.
Theorem~\ref{thm:D} treats an interval projection without a prescribed
period, and Theorem~\ref{thm:E} treats columns with gaps.
Section~\ref{sec:shears} gives a tile with three pairwise incompatible
shears and a different, lattice complement.

\section{An annihilator from an auxiliary partition}\label{sec:cut}

Put $\tau_t f(x)=f(x-t)$ and use the same notation for translation
of measures. The overlap $|\Omega\cap(\Omega+t)|$ is continuous in $t$
and positive at zero. As two distinct tiles have null intersection,
there is a common lower bound on distances between distinct centers in
any tiling. In particular the centers are countable. Boundedness of
$\Omega$ and almost everywhere coverage give a common covering radius
for the centers. Thus every complement is a Delone set, that is, uniformly
discrete and relatively dense. These observations apply in any dimension.

\begin{prop}\label{prop:cut}
Suppose a bounded measurable set of positive measure tiles $\R^d$ with
an FLC complement $A$. There is a nonzero finitely supported integer
measure $P$ on $\R^d$ such that
\begin{equation}\label{ann}
                         P*\mu_A=0.
\end{equation}
\end{prop}

\begin{proof}
Choose $R$ larger than the covering radius of $A$ and set
$Q=[-R,R)^d$. Assign each point to the lexicographically first center
$a$ for which the point belongs to $a+Q$. The assigned part of $a+Q$,
translated back by $-a$, is
\[
 Q\ \setminus\!
 \bigcup_{\substack{e\in(A-a)\cap(-2R,2R)^d\\e<_{\rm lex}0}} (e+Q).
\]
It is a finite disjoint union of half-open boxes, possibly empty. Enlarge
the pointed patch about $a$ to include every $b-a$ for which $b+\Omega$
can meet $a+Q$. A fixed radius suffices. There are only finitely many
patches $p=p(a)$ by FLC. Write $C_p$ for the assigned set at the origin
and $D_p$ for the set of offsets in the patch.

For $e\in D_p$ put $U_{p,e}=\ind_{C_p}\tau_e F$. Partitioning first
a cell and then a tile gives two identities in $L^1_c(\R^d)$,
\begin{equation}\label{fragments}
 \ind_{C_p}=\sum_{e\in D_p}U_{p,e},\qquad
 F=\sum_{\substack{a\in A\\b-a\in D_{p(a)}}}
                \tau_{a-b}U_{p(a),b-a}\quad(b\in A).
\end{equation}
Both are finite. In the second identity the term at $a$, evaluated at
$x$, is $\ind_{C_{p(a)}}(x+b-a)F(x)$.

Let $\mathcal R=\Q[\R^d]$ be the convolution algebra of finitely
supported rational measures, and let $K=\Frac(\mathcal R)$.
Lexicographically last terms multiply, so $\mathcal R$ is a domain.
The $\mathcal R$-module $\mathcal M=L^1_c(\R^d)$, with functions
identified almost everywhere, embeds in $K\otimes_{\mathcal R}\mathcal M$.
Indeed, for $0\ne H\in\mathcal R$ the exponential polynomial $\widehat H$
is nonzero by independence of distinct characters. Its nonzero set is
dense by analyticity. Thus $H*f=0$ forces $\widehat f=0$ by continuity,
which proves torsion-freeness.

On the $K$-span of the cell indicators define a linear functional with
values in $K$ by assigning to each indicator its mixed distributional
derivative $\mathcal D=\partial_1\cdots\partial_d$. For a box the image is
\[
  \mathcal D\ind_{\prod_j [a_j,b_j)}
              =\bigotimes_{j=1}^d(\delta_{a_j}-\delta_{b_j}).
\]
To see that the assignment respects every relation, clear denominators
and differentiate the resulting identity in $\mathcal M$.
It is injective as well. After clearing denominators, a zero image means
$\mathcal D f=0$ for a compactly supported integrable function $f$.
Its transform vanishes off the coordinate hyperplanes and hence everywhere.

Extend the functional to the finite-dimensional $K$-span obtained by
adjoining $F$ and all $U_{p,e}$. Choose the extension $\Lambda$ with
$\Lambda(F)\ne0$. This is automatic if $F$ belongs to the cell span,
and otherwise $F$ can be chosen as the first new basis vector.
Choose $0\ne H\in\mathcal R$ clearing all denominators of these finitely
many images. Put
\[
          P=H\Lambda(F),\qquad V_{p,e}=H\Lambda(U_{p,e}).
\]
Applying $H\Lambda$ to \eqref{fragments} gives
\[
  \sum_{e\in D_p}V_{p,e}=H*\mathcal D\ind_{C_p},\qquad
  \tau_b P=\sum_{\substack{a\in A\\b-a\in D_{p(a)}}}\tau_a V_{p(a),b-a}.
\]
Now sum over $b$. The supports of all $V_{p,e}$ lie in one bounded set,
so only finitely many terms meet any given compact set. Regrouping yields
\[
 \begin{aligned}
 P*\mu_A
    &=\sum_{a\in A}\tau_a\sum_{e\in D_{p(a)}}V_{p(a),e}\\
    &= H*\mathcal D\left(\sum_{a\in A}\tau_a\ind_{C_{p(a)}}\right)
      =H*\mathcal D1=0 .
 \end{aligned}
\]
The only differentiation in this last equality is of a locally finite
sum of cell indicators. The algebraic functional has been used solely on
finite identities. Clearing numerical denominators gives \eqref{ann}.
\end{proof}

For a simple instance take the union of $[0,1)\times[0,a)$ and
$[a,1+a)\times[a,1)$, $0<a<1$. Cutting the second rectangle at
$x=1$ and translating its overhang by $(-1,0)$ reassembles the unit
square. Here the tile itself is a sum of box indicators, and its eight
signed corner atoms cancel modulo $\Z^2$. For a measurable tile only
the auxiliary cells need have this form.

\section{Directions of recurrence in the hull}\label{sec:hull}

We return to the plane. We use local convergence of uniformly separated
sets, equivalently vague convergence of their counting measures. A sequence
with common separation and covering bounds has a convergent subsequence
by diagonal extraction on balls. At radii avoiding the limit points on
the boundary, the points in the ball can be matched with those of the
limit with errors tending to zero. Translation continuity in $L^1$ and
the uniform local count bound therefore pass \eqref{tiling} to the
limit in $L^1_{\rm loc}$. For an FLC set $A_0$, every hull member $A$
satisfies $A-A\subset A_0-A_0$ since the latter is locally finite.
After aligning a marked point, patches of fixed radius match exactly
for all sufficiently large indices, using a slightly larger ball if
necessary.

A compact hull contains a minimal hull by the nested intersection
property. In a minimal hull any pointed patch recurs relatively densely.
Indeed, the occurrence of that patch with anchor in a small open ball
is an open condition by the preceding matching property. Translates of
this open set cover the minimal hull and a finite subcover gives the
assertion.

\subsection{From dilation to differences}
Write $\Delta_v=I-\tau_v$. We give the dilation argument here in
the group of real translations. Related arguments for configurations
on lattices occur in Kari and Szabados \cite{KS}, Bhattacharya \cite{Bh}
and Greenfeld and Tao \cite{GTdiscrete,GTvariants}.

\begin{lemma}\label{lem:dilate}
If $\mu_A$ satisfies \eqref{ann} for a nonzero integer measure of finite
support, then for some nonzero $v_1,\ldots,v_r$,
\begin{equation}\label{product}
                 \Delta_{v_1}\cdots\Delta_{v_r}\mu_A=0.
\end{equation}
\end{lemma}
\begin{proof}
Translate $P$ so that $0$ belongs to its support $D$, and write
$P^{(n)}=\sum_{t\in D}p_t\delta_{nt}$, where $P^{(1)}=P$.
For a prime $p>\sum_t|p_t|$, the identity $P^{*p}*\mu_A=0$ reduces
modulo $p$ to $P^{(p)}*\mu_A=0$ modulo $p$. Each resulting coefficient
has absolute value less than $p$, since $\mu_A$ has coefficients zero
or one. Hence $P^{(p)}*\mu_A=0$ over the integers. This can be iterated
with unchanged coefficient bound.

Let $M$ be the product of the primes at most $\sum_t|p_t|$. Every
$1+kM$ with $k\ge0$ has only larger prime factors, so
\[
                 \sum_{t\in D}p_t\tau_{(1+kM)t}\mu_A=0 .
\]
Let $S$ advance $k$ by one. Apply $\prod_{t\in D\setminus\{0\}}
(S-\tau_{Mt})$ to this identity. Each term with $t\ne0$ disappears
and the remaining term is $p_0\prod_{t\ne0}\Delta_{Mt}\mu_A$.
The support cannot be a singleton for a nonempty $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take a minimal member $A$ of the hull. By Proposition~\ref{prop:cut}
and Lemma~\ref{lem:dilate} we can choose a product \eqref{product} of
shortest length. Set
\[
 D_i=\prod_{j\ne i}\Delta_{v_j}\mu_A,\qquad X_i=\supp D_i,\qquad
 E=\left\{\sum_{i\in I}v_i:I\subset\{1,\ldots,r\}\right\}.
\]
Each $D_i$ is nonzero and invariant under $v_i$. Also $X_i\subset A+E$,
which has FLC. Each $X_i$ is relatively dense. Indeed a nonzero
coefficient of $D_i$ can be read from a bounded patch about any one
contributing center. Every recurrence of this patch reproduces the
coefficient at the same relative position.

The $v_i$ are pairwise nonparallel. Otherwise an irrational ratio gives
two full progressions in $X_i$ and $X_j$ with infinitely many differences
in a bounded set. For a rational ratio replace both vectors by a common
nonzero multiple $u$, using divisibility of $1-X^n$ by $1-X$ for
$n\in\Z$ in the Laurent ring. If $\Delta_u^2 B=0$ for the remaining
product $B$ applied to $\mu_A$, the coefficients along each $u$-orbit
are affine in the orbit index. They are bounded, hence constant.
Dropping one factor contradicts minimality.

For $r=1$ we have a period. Suppose $r\ge2$. For $i\ne j$ let
$L_{ij}=\Z v_i+\Z v_j$. The set $X_i-X_j$ is locally finite and
$L_{ij}$-invariant. A compact fundamental parallelogram shows that it
is a finite union of $L_{ij}$-cosets. Fixing a point of $X_j$ puts
$X_i$ in finitely many such cosets. For any third index $k$, intersection
with the analogous cover for $L_{ik}$ puts $X_i$ in finitely many cosets
of $L_{ij}\cap L_{ik}$. Relative density forces this intersection to
have rank two. Thus all $v_i$ lie in $\Q v_1+\Q v_2$, and
\[
                            L=\sum_i\Z v_i
\]
is a lattice. Here we have used the planar fact that two nonparallel
progressions generate a lattice of full rank.

It remains to account for centers that may cancel in the differences.
Restrict $\mu_A$ to any occupied coset of $L$. All factors preserve
that coset, so the product still annihilates the restriction. Choose
a shortest annihilating subproduct there and omit one of its factors,
say $\Delta_{v_i}$. The resulting measure has nonempty $v_i$-invariant
support on the coset, contained in $A+E$. Assign this coset to $i$.
Let $Y_i$ be the union of these supports over all cosets assigned to $i$.
For any $j\ne i$, $Y_i-X_j$ is locally finite and $L_{ij}$-invariant.
As before $Y_i$ meets only finitely many $L_{ij}$-cosets, hence only
finitely many $L$-cosets. Every occupied coset has been counted.
\end{proof}

\subsection{Repeating a strip}
The following observation will also be used for regions that occupy
only part of the plane. We write $\pi(x,y)=x$.

\begin{lemma}\label{lem:strip}
Suppose $A$ has FLC and period $(0,1)$, and
$F*\mu_A=\ind_{U\times\R}$ for a measurable $U\subset\R$.
If $U=\R$ and $A$ is relatively dense, or if $U$ has period $p>0$
and $\pi(A)$ contains a full progression of step $p$, the region has
a tiling by $\Omega$ with periods $(0,1)$ and $(L,s)\in A-A$, $L>0$.
In the second case one can take $L\in p\Z$.
\end{lemma}

\begin{proof}
Take $D>1$ with $\Omega\subset[-D,D]^2$. There are two centers with
identical pointed patches of radius $10D$ and difference $(L,s)$ with
$L>4D$. Indeed, choose among centers with unbounded first coordinates,
using the specified progression in the second case, and apply FLC.
The vertical period extends the agreement, after translation, to the
whole strips of horizontal radius $2D$ about those centers. To check
this one need only compare points within vertical distance one of the
anchors. Repeat the centers between the two vertical lines, including
the left line and excluding the right, by $(L,s)$. At distance at most
$D$ from a seam all possible contributing centers match a translate
of the original configuration. Away from the seams they lie in one
strip. The target region is unchanged by the repetition.
\end{proof}

This proves the forward implication of Theorem~\ref{thm:A} in the
one-period case after a linear change of coordinates. For the other
case the proof of Theorem~\ref{thm:B} gives both a lattice $L$ and
\eqref{product} with all $v_i\in L$.

\section{A simultaneous normal form}\label{sec:normal}

Change linear coordinates so that $L=\Z^2$ and write
\[
 A\subset\bigcup_{\ell=1}^s(t_\ell+\Z^2),\qquad
 b_\ell(x)=\ind_A(t_\ell+x)\quad(x\in\Z^2),
\]
using distinct cosets. For a tuple $a=(a_\ell)$ define
\[
 [a]=\sum_{\ell=1}^s\sum_{x\in\Z^2}a_\ell(x)\delta_{t_\ell+x}.
\]
Thus $F*[b]=1$, and every $b_\ell$ is annihilated by the product
in \eqref{product}. We have $r\ge2$. Write $w_i$ for a primitive
lattice vector parallel to $v_i$, and choose $u_i\in\Z^2$ with
$w_i\wedge u_i=1$, where $w\wedge x=\det(w,x)$.

The following form of the argument of \cite[Section~8]{GTvariants}
keeps the same shifts for the whole tuple. We give the proof to specify
the dependence on the residue classes.

\begin{prop}\label{prop:normal}
After taking a limit of simultaneous lattice translates of $b$,
still denoted by $b$, there are a positive integer $q$, integer
$q\Z^2$-periodic functions $c_\ell$, and functions
$h_{\ell i}\colon\Z^2\to[0,1]$ invariant under $qw_i$, with
\begin{equation}\label{normal}
          b_\ell=c_\ell+\sum_{i=1}^r h_{\ell i},\qquad F*[b]=1.
\end{equation}
For each $\ell$ and residue $x_0+q\Z^2$ there are three possibilities.
\begin{enumerate}
\item $c_\ell$ is zero or one and all the $h_{\ell i}$ vanish.
\item $c_\ell=0$ and a single $h_{\ell i}$ is binary, with all others zero.
\item $c_\ell=-1$ and precisely three terms occur. Each has the form
\begin{equation}\label{phase}
 h_{\ell i}(x_0+qz)=\fr{\alpha(w_i\wedge z)+\beta},
 \qquad 1,\alpha,\beta\ \text{linearly independent over }\Q.
\end{equation}
\end{enumerate}
Here $\{t\}=t-\lfloor t\rfloor$. Parameters may depend on $\ell,i,x_0$.
\end{prop}

\begin{proof}
\emph{Directional averages.}
Choose $q_0$ so that each $q_0w_i$ is a multiple of $v_i$.
Let $E_i$ denote averaging along $q_0w_i$ with a translation-invariant
mean on $\Z$, for instance an ultralimit of interval averages. These
positive contractions commute with translations. The ordered product
$(I-E_1)\cdots(I-E_r)b_\ell$ is zero. Indeed it is the iterated mean
of products of differences with steps $n_iq_0w_i$, each of which
vanishes by \eqref{product}. No commutation between means is needed.
In the expansion, a term with two or more averages is invariant by
two nonparallel vectors. Thus \eqref{normal} holds initially for
$h_{\ell i}=E_i b_\ell$ and a real periodic $c_\ell$.

\emph{Polynomial phases.}
Take a common multiple $p$ of $q_0$ and all the square periods of the
$c_\ell$, so they have period group containing $p\Z^2$. Choose $q_*$
a multiple of $p$ with
\[
             q_*\Z^2\subset\Z p w_i+\Z p w_j\qquad(i\ne j).
\]
On $x_0+q_*\Z^2$ the value of $h_{\ell i}(x_0+q_*z)$ depends only
on $m=w_i\wedge z$. For each $j\ne i$ choose a multiple of $pw_j$
congruent to $q_*u_i$ modulo $\Z p w_i$. Apply the product of the
$r-1$ differences by these shifts to \eqref{normal}. Every shift is
in $p\Z^2$, so it kills the periodic term under differencing. The
$j$th difference also kills $h_{\ell j}$. On $h_{\ell i}$ they all
act as the same unit difference in $m$. The resulting difference of
order $r-1$ is integer-valued.

Modulo one this gives a polynomial in $m$ of degree at most $r-2$,
by Newton interpolation in the binomial basis, iterated both forwards
and backwards. Refine $q_*$ to $q_1=Nq_*$ so as to remove the
nonconstant rational terms modulo one. Indeed, in the ordinary power
basis take $N$ divisible by the denominators of all rational
nonconstant coefficients in all the lists. Under $m\mapsto a+Nm$
each such term becomes constant modulo one. If any nonconstant
irrational coefficient remains, the highest such coefficient stays
irrational. We now have either a constant phase or a polynomial phase
of positive degree with irrational leading coefficient.

\emph{A common shift limit.}
On the pointwise compact orbit closure of the tuple $(b,c,h)$ under
$q_1\Z^2$, choose an invariant probability by taking a weak limit of
averages over growing squares. The identities \eqref{normal} persist
because only finitely many sites enter the convolution on a compact region,
and the binary coordinates there eventually agree with their limits.
All directional invariances and periodic constants persist. For a
polynomial phase, translation preserves the leading coefficient and
one can pass to a limit of the lower coefficients modulo one. The map
$[0,1]\to\T=\R/\Z$ is continuous, so this describes even the possible
values at integral phases. A constant phase gives a constant entry
unless it is zero modulo one, in which case the entry is binary.

\emph{Binary entries.}
Choose $Q_1$ divisible by $q_1$ with
$Q_1\Z^2\subset\Z q_1 w_i+\Z q_1 w_j$ for each pair $i\ne j$.
Fix $x-y\in Q_1\Z^2$. The event
\[
             h_{\ell i}(x)=1,\qquad h_{\ell i}(y)=0
\]
is invariant under $q_1w_i$. On this event the averages of
$b_\ell(x+nq_1w_i)-b_\ell(y+nq_1w_i)$ for $0\le n<N$ tend to one.
Indeed, for $j\ne i$, writing $x-y=a q_1w_i+b q_1w_j$ reduces the
two sums for $h_{\ell j}$ to translates of one another by $a$ indices,
giving an error at most $2|a|/N$. The periodic term cancels.
Integrating over the event and using invariance shows that the
difference at $n=0$ equals one almost surely there. All the countably
many comparisons hold simultaneously almost surely.

Consequently every varying binary entry equals $b_\ell$ on its
$Q_1$-residue. If two vary there, their common restriction has both
periods $Q_1w_i,Q_1w_j$. Choose a final multiple $q$ of $Q_1$ with
$q\Z^2\subset\Z Q_1w_i+\Z Q_1w_j$ for every such pair, using all
pairs to make the choice deterministic. On each $q$-residue at most
one binary entry varies. The chosen probability is still invariant
under $q\Z^2$.

\emph{Counting the varying phases.}
On each final residue, Weyl's polynomial equidistribution theorem
on growing integer squares gives uniform distribution modulo one
for each nonconstant phase. For a pair, Weyl's criterion reduces
joint uniform distribution to the same theorem for every nonzero
integer linear combination of the two phases. For unequal degrees
the highest term of every nontrivial integer combination is irrational
in some coefficient. For equal degrees $d$, the powers
$(w_i\wedge z)^d,(w_j\wedge z)^d$ are independent rational forms.
If an integer combination of the phases had rational top coefficients,
solving a nonsingular rational minor would force the corresponding
nonzero multiples of the leading coefficients to be rational.
It follows that the entries have limiting means $1/2$, variances $1/12$
and pairwise covariances zero. The exceptional integral phases have
density zero, as follows by taking arbitrarily short arcs about zero.

When a binary entry varies it equals $b_\ell$ there. Subtracting it
leaves a constant sum, so the variance calculation excludes all varying
polynomial phases. Otherwise absorb the constant entries and let $k$
count the nonconstant polynomial phases. One or two cannot sum to a
constant modulo one by the preceding equidistribution. The variance
of their sum is $k/12$, which is at most $1/4$ because $b_\ell$ is
binary. Thus $k=0$ or $3$. For $k=3$ equality forces mean $1/2$
for $b_\ell$ and hence constant term $-1$.

The three phases must be linear. Their sum is constant modulo one,
so its nonconstant coefficients are rational by taking finite
differences on $\Z^2$. In degree $d\ge2$, the $d$th powers of up to
three pairwise nonparallel rational linear forms are independent.
Use two as coordinates and compare a mixed coefficient for the third.
If the highest degree were at least two, rational linear algebra would
therefore make each coefficient of that degree in the univariate
phases rational, a contradiction.

\emph{Intercepts.}
For each linear phase the slope $\alpha$ is a fixed irrational number
modulo one, also after the deterministic refinements. The intercept
modulo one has a distribution invariant under rotation by $\alpha$,
by translating along $qu_i$. This distribution has no atoms. Almost
surely $\beta$ avoids the countable set $\Q+\Q\alpha$ modulo one.
In particular no integer argument hits an integral phase. Choose a
single realization satisfying these conclusions for the whole tuple.
Absorb all constant entries on each residue into $c_\ell$ and set them
to zero there. This preserves $qw_i$-invariance. The possible constants
in \eqref{normal} are now exactly those stated.
\end{proof}

\section{Fourier coefficients and rational spaces of rows}\label{sec:rows}

A one-dimensional uniqueness observation will be used twice. The
kernel and weights in the first application may be complex.

\begin{lemma}\label{lem:block}
Let $0\ne f\in L^1_c(\R)$. Two point measures with locally finite
supports and the same convolution by $f$ coincide if they agree on an open interval
longer than the diameter of the essential support of $f$.
In particular, if $f*\nu$ is constant and $\nu$ is supported on
finitely many cosets of $\Z$ with coefficients in a finite set, then
$\nu$ has a positive integer period.
\end{lemma}

\begin{proof}
Let $a,b$ be the essential endpoints of $f$. In the difference of the
measures consider the first nonzero atom $t$ to the right of the gap
of agreement, allowing the right endpoint. At points just to the right
of $t+a$, no atom to the left of the gap can contribute, and the next
atom to the right cannot yet contribute. The translate from $t$ is
nonzero on a set of positive measure in every such interval. This is
impossible. Reflection treats the left side. For the last assertion
record the weights, including zeros, on successive unit intervals.
Two equal blocks of sufficiently many intervals occur by finiteness.
Compare the corresponding integer translates.
\end{proof}

Fix a direction $i$ and abbreviate $w=w_i$, $u=u_i$,
$h_i=(h_{\ell i})_\ell$. Put
\begin{equation}\label{Bi}
      B_i=\prod_{j\ne i}\Delta_{qw_j}[b]
         =\prod_{j\ne i}\Delta_{qw_j}[h_i].
\end{equation}
The second equality follows from \eqref{normal}. In particular $B_i$
has period $qw$, bounded integer coefficients, and $F*B_i=0$ since
$r\ge2$.

Use coordinates $s w+t u$. Reindex each coset by choosing
$d_{\ell i}\in\Z^2$ so that
\begin{equation}\label{offset}
       t_\ell+d_{\ell i}=\theta_\ell w+\rho_\ell u,\qquad
                   0\le\theta_\ell,\rho_\ell<1 .
\end{equation}
This convention depends on $i$. In particular the value formerly at
index $x$ is now at index $x-d_{\ell i}$. For each distinct $\rho_\ell=\rho$
and $m\in\Z$ record the weights on $t=\rho+m$ in one longitudinal
period $0\le s<q$. The coordinates of the vector are
\[
        p=(\ell,a),\qquad \rho_\ell=\rho,\quad 0\le a<q,\quad
        a\in\Z,\qquad s_p=\theta_\ell+a .
\]
They are distinct positions. Write $H_{i,\rho}(m)$ for the vector of
$[h_i]$ and $J_{i,\rho}(m)$ for that of $B_i$. For example,
\[
        H_{i,\rho}(m)_{\ell,a}=h_{\ell i}(d_{\ell i}+a w+m u).
\]
For $k\in\Z$ define
\[
 f_k(t)=\int_{\R} F(s w+t u)\,\ee{ks/q}\dd s,\qquad
 L_{k,\rho}(V)=\sum_p V_p\,\ee{k s_p/q}.
\]
Call $k$ active if $f_k\ne0$ in $L^1$.

\begin{prop}\label{prop:rows}
There are a common multiple $Q$ of $q$, integer matrices $M_{i,\rho}$
and real vectors $C_{i,\rho,b}$ such that
\begin{equation}\label{roweq}
       M_{i,\rho}H_{i,\rho}(b+Qm)=C_{i,\rho,b}
                  \quad (0\le b<Q,\ m\in\Z).
\end{equation}
Any vector in $\ker M_{i,\rho}$, placed at the positions $s_p$ on
one row at any transverse height and repeated by $qw_i$, has zero
convolution with $F$.
\end{prop}

\begin{proof}
Taking the $k$th Fourier coefficient on the circle of length $q$ in
$F*B_i=0$, and multiplying by $q$, gives
\begin{equation}\label{fourierrow}
  f_k*\sum_{\rho,m}L_{k,\rho}(J_{i,\rho}(m))\,\delta_{\rho+m}=0.
\end{equation}
Indeed, unfolding the period integral for one atom gives the translate
of $f_k$ multiplied by its longitudinal character. Fubini applies
since only finitely many transverse rows contribute locally. The same
$f_k$ occurs for all $\rho$ and all $\ell$. This uses translation of
one fixed tile.

For active $k$ the kernel in \eqref{fourierrow} is nonzero and compactly
supported. The integer vectors $J_{i,\rho}(m)$ take only finitely many
values, hence so do the complex weights for this $k$.
Lemma~\ref{lem:block} gives periodicity in $m$, simultaneously for all
$\rho$. Although there may be infinitely many active $k$, for each
$\rho$ a finite subset of their forms spans the space of all active
forms over $\C$. Taking a common multiple of the periods for the
union of these finite subsets gives an integer $T>0$ valid for every
active form.

Let $S_w$ denote cyclic translation by $w$ within the period. It
permutes $a$ within each coset $\ell$, so
$L_{k,\rho}(S_w V)=\ee{k/q}L_{k,\rho}(V)$ even for mutually
incommensurable offsets $\theta_\ell$. Define
\begin{equation}\label{N}
 N_{i,\rho}=\spanR\big\{
 S_w^a\big(J_{i,\rho}(m+T)-J_{i,\rho}(m)\big):
                          m\in\Z,\ 0\le a<q\big\}.
\end{equation}
It is a rational subspace, being spanned by integer vectors. Every
active form vanishes on it. For a single repeated row with vector in
$N_{i,\rho}$ every longitudinal Fourier coefficient of the convolution
vanishes, either by this fact or because $f_k=0$. Uniqueness of Fourier
series in $L^1$ and Fubini give the asserted zero convolution at any
choice of row height.

We next pass from $J$ to $H$. Choose $R$ a common multiple of $T$
and all $q|w\wedge w_j|$ for $j\ne i$. Writing
$w_j=a_jw+b_ju$ with $b_j=w\wedge w_j\ne0$ gives
\[
  \tau_{Ru}=(\tau_{qw_j})^{R/(qb_j)}\quad
                \text{on }qw\text{-periodic measures}.
\]
Consequently $\Delta_{Ru}=\mathcal P_j\Delta_{qw_j}$ there, with
$\mathcal P_j$ a finite integral Laurent polynomial in $\tau_{qw_j}$
(the exponent may be negative). By \eqref{Bi},
\begin{equation}\label{diffrow}
         \Delta_{Ru}^{\,r}[h_i]
            =\left(\prod_{j\ne i}\mathcal P_j\right)\Delta_{Ru}B_i .
\end{equation}
Rows of $\Delta_{Ru}B_i$ lie in $N_{i,\rho}$ by telescoping with
step $T$. Lattice translations preserve $\rho$ and only shift the
integer row number and cyclically permute the longitudinal coordinates.
Thus the right side of \eqref{diffrow} also has its rows in $N_{i,\rho}$.
Modulo this space $H_{i,\rho}$ has zero $r$th difference of step $R$.
On each such progression it is polynomial and bounded, hence constant.

By rational row reduction take an integer matrix $M_{i,\rho}$ with
real kernel $N_{i,\rho}$. This includes $B_i=0$, when one can take
the identity matrix. Take $Q$ divisible by $q$ and the $R$ obtained
in every direction. This proves \eqref{roweq}.
\end{proof}

The row length in \eqref{roweq} is still $q$. Only the transverse
progressions have been refined to step $Q$. Each $qw_i$-orbit of
each $h_{\ell i}$ occurs in exactly one vector of \eqref{roweq},
at one coordinate and for one value of $m$.

For example, take longitudinal period four, positions $0,1,2,3$ and
section $[0,1)\cup[2,3)$. The convolution of a repeated row $V$ with
this section has values $V_0+V_2$ and $V_1+V_3$ on alternate unit
intervals. Hence its kernel is generated by $(1,0,-1,0)$ and the
cyclic shift $(0,1,0,-1)$. Four binary rows give constant coverage one.
In general \eqref{N} only needs to supply a rational subspace of the
kernel large enough to contain the differences of rows.

\section{Rational approximation with fixed offsets}\label{sec:round}

We give the approximation step separately. The following lemma isolates
the part of \cite[Proposition~7.6 and Section~9]{GTvariants} needed here.
All vector spaces of parameters in the lemma are over $\Q$.

\begin{lemma}\label{lem:round}
Let $V\subset\R$ be finite dimensional and contain $1$. Fix a finite list
of pairs $\alpha_j,\beta_j\in V$ with $1,\alpha_j,\beta_j$ independent
for each $j$. Suppose a finite family of conditions holds, each of the
form
\begin{equation}\label{cond}
 C+\sum_{\nu=1}^l A_\nu
 \fr{\alpha_{j_\nu}(L_\nu(y)+\kappa_\nu)+\beta_{j_\nu}}\in E
                         \qquad (y\in\Z^h).
\end{equation}
Here $C\in V^k$, $A_\nu\in\Q^k$, $E\subset\Q^k$ is finite,
$L_\nu$ is an integral linear form and $\kappa_\nu\in\Z$.
There exists a $\Q$-linear $\Phi\colon V\to\Q$ fixing $1$ such that
all conditions persist on replacing $C,\alpha_j,\beta_j$ by their
images. Moreover $\Phi(\alpha_j)m+\Phi(\beta_j)\notin\Z$ for every
$j$ and every $m\in\Z$.
\end{lemma}

\begin{proof}
With an empty list of pairs the assertions are immediate. Otherwise
choose a basis $1,e_1,\ldots,e_d$ of $V$, dividing the $e_i$ by a
common denominator if necessary, so that
\[
 \alpha_j=r_j+n_j\cdot e,\qquad
 r_j\in\Q,\quad n_j\in\Z^d,\qquad e=(e_1,\ldots,e_d).
\]
Take $D>0$ clearing the denominators of the $r_j$.

\emph{A finite system over the rationals.}
For each condition fix $y\equiv a\bmod D$ coordinatewise.
Write $L_\nu(y)=\sum_t l_{\nu t}y_t$. For a variable linear map
$\Psi\colon V\to\R$ fixing $1$ and free variables $\xi_t\in\T^d$,
replace the expression inside the $\nu$th fractional part by
\begin{equation}\label{relax}
 r_j L_\nu(a)+\sum_t l_{\nu t}n_j\cdot \xi_t
                +\Psi(\beta_j+\kappa_\nu\alpha_j),\qquad j=j_\nu.
\end{equation}
Also replace $C$ by $\Psi(C)$. Require membership in $E$ for every
tuple $(\xi_t)$ at which none of the expressions \eqref{relax} is
integral. The inclusion $\Psi_0\colon V\hookrightarrow\R$ satisfies
this requirement. Indeed the tuples $(y_t e\bmod1)_t$ are dense in
the product torus even with the specified residues, by Kronecker's
theorem and independence of $1,e_1,\ldots,e_d$. At these tuples we
recover the original conditions. At continuity points we can pass
to the limit since $E$ is closed.

Restrict $x=(\Psi(e_i))_i$ to a bounded open box with rational endpoints
about $e$, and represent the $\xi_t$ in $[0,1)^d$. Only finitely many
floors in \eqref{relax} are possible. For each choice of floors the
requirements, including omission of the discontinuities, involve only
rational affine comparisons in $x$ and the $\xi_t$. In particular the
coefficients of the free variables in \eqref{relax} do not vary with $x$.
Eliminating the free variables leaves a finite Boolean combination of
rational affine comparisons in $x$. For instance one can negate the
universal statement, put the inequalities in disjunctive normal form
and eliminate one real variable at a time by comparing all lower bounds
with all upper bounds, retaining strict endpoints. Since $e$ is on
no proper rational affine hyperplane, the truth values are constant on
some open neighborhood of $e$. All the requirements hold there.

\emph{Avoiding the discontinuities.}
Write $\beta_j=s_j+b_j\cdot e$ with rational coordinates. Assign distinct
primes $p_j$ to the pairs, avoiding every denominator prime of every
coordinate of every $\alpha_j,\beta_j$, including $r_j,s_j$.
The two rows $n_j,b_j$ have rank two, so we may also avoid the numerator
primes of a nonzero minor for each pair. Choose $u$ modulo $p_j$ with
\[
             n_j\cdot u=0,\qquad b_j\cdot u\ne0\pmod {p_j}.
\]
The Chinese remainder theorem combines these choices modulo
$P=\prod_j p_j$. For arbitrarily large integers $L$ coprime to $P$,
put $\Phi(e_i)=u_i/(PL)$, $\Phi(1)=1$. Varying the lifts of the
$u_i$ by multiples of $P$ gives mesh $1/L$ in each coordinate, so
the vector can be placed in the required neighborhood. At $p_j$ the
number $\Phi(\alpha_j)$ is integral in the local ring $\Z_{(p_j)}$,
whereas $\Phi(\beta_j)$ has valuation $-1$. No integer argument can
now give an integral phase. Substitute $\xi_t=y_t(\Phi(e_i))_i\bmod1$
in \eqref{relax} to recover all the required conditions.
\end{proof}

The need to avoid integral phases can be seen in the expression
\[
 \fr{\alpha y+\beta}+\fr{-\alpha x+2\beta}
             +\fr{\alpha(x-y)-3\beta}-1 .
\]
The three arguments sum to zero, so the expression is binary whenever
none is integral. Taking $\beta=0$ gives $-1$ at the origin for every
$\alpha$. The choices $\alpha=2/7$, $\beta=1/5$ avoid all integral
phases on $\Z^2$. The resulting pattern has $28$ ones per $7$ by $7$
square. Indeed the mean of $\{2m/7+t\}$ over $m$ modulo seven is
$(3+\{7t\})/7$, giving a mean of $4/7$ for the displayed expression.

\subsection{The two families of conditions}
Each coordinate of $H_{i,\rho}(b+Qm)$ is identically zero, a binary
variable, or a fractional part $\{\alpha m+\beta\}$ as in
Lemma~\ref{lem:round}. Indeed, passing from \eqref{phase} to a row of
step $Q$ multiplies a slope by $Q/q$ and shifts an intercept by an
integer multiple of the old slope. These operations preserve the stated
independence. Keep the same classification if a binary coordinate has
become constant on refinement.

Consider a site $x_0+Qz$ on coset $\ell$. Using \eqref{offset}, write
\[
       w_i\wedge(x_0-d_{\ell i})=b+Q\kappa,\qquad 0\le b<Q.
\]
Its longitudinal coordinate is fixed modulo $q$, and the row argument
of its entry is
\begin{equation}\label{kappa}
                        m=w_i\wedge z+\kappa .
\end{equation}
Thus there are finitely many site conditions of type \eqref{cond}.
On every residue of the third kind in Proposition~\ref{prop:normal}
the sum of the three fractional parts with arguments \eqref{kappa}
must lie in $\{1,2\}$ for all $z\in\Z^2$. The other two kinds impose
no restrictions on binary choices.

For the row conditions let $H^{\rm fr}_{i,\rho}$ retain just the
fractional coordinates, setting the others to zero. Let
$\mathcal W_{i,\rho,b}$ consist of all zero-one vectors supported
on the designated binary coordinates of this row type. Then impose
\begin{equation}\label{fill}
 C_{i,\rho,b}-M_{i,\rho}H^{\rm fr}_{i,\rho}(b+Qm)
                   \in M_{i,\rho}\mathcal W_{i,\rho,b}
                          \qquad(m\in\Z).
\end{equation}
The right side is a fixed finite set of integer vectors.
Condition \eqref{roweq} witnesses \eqref{fill}. Conversely any choice
of witnessing vectors in \eqref{fill} can be used simultaneously.
Indeed each binary entry belongs to a single row at a single argument, and
its only site condition is that it be binary.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
Take $V$ spanned over $\Q$ by $1$, all the row slopes and intercepts,
and all coordinates of the $C_{i,\rho,b}$. Apply
Lemma~\ref{lem:round} to the site and row conditions together.
The substituted fractional parts are periodic in $m$. For each row type
choose the same witnessing vector whenever the substituted left side
of \eqref{fill} repeats. The resulting entries $h'_{\ell i}$ are
periodic by $qw_i$ and by a common multiple of $Qu_i$ in their
respective directions. In particular a common finite-index sublattice
of $\Z^2$ preserves them all. By the site conditions each function
\[
                         b'_\ell=c_\ell+\sum_i h'_{\ell i}
\]
takes values in $\{0,1\}$.

One must still check the physical covering equation. In general the
image of an old fractional part under $\Phi$ differs from the fractional
part of the substituted argument. But all old entries lie in $V$,
and applying $\Phi$ entrywise to \eqref{normal} gives
\begin{equation}\label{pointwise}
               b_\ell=c_\ell+\sum_i\Phi(h_{\ell i})
\end{equation}
because $b_\ell,c_\ell$ are integers. The old row equation and the
new filling yield
\[
    M_{i,\rho}H'_{i,\rho}(b+Qm)
       =\Phi(C_{i,\rho,b})
       =M_{i,\rho}\Phi\big(H_{i,\rho}(b+Qm)\big).
\]
Proposition~\ref{prop:rows} kills the difference after convolution by
$F$, one row at a time. Although the values of $\Phi(h_{\ell i})$ need
not be bounded across rows, only finitely many rows contribute on any
compact set, by boundedness of $\Omega$. Hence \eqref{pointwise} gives
\[
             F*[b']=F*[c]+\sum_i F*[\Phi(h_i)]= F*[b]=1.
\]
The sites with $b'_\ell(x)=1$ on the distinct cosets $t_\ell+\Z^2$
therefore give a fully periodic complement. Undoing the coordinate
change completes the forward implication. Conversely a separated set
invariant under a full-rank lattice has finitely many representatives
in a fundamental parallelogram. Its difference set is contained in
finitely many cosets of the same lattice, which proves FLC.
\end{proof}

\begin{cor}\label{cor:int}
If the original FLC complement is contained in $\Z\times\R$, a fully
periodic complement can be chosen in $\Z\times\R$.
\end{cor}
\begin{proof}
After passing to a minimal hull translate one center to the origin.
Differences belong to the original difference set, so all first
coordinates are again integral. In the one-period case the repeating
vector of Lemma~\ref{lem:strip}, in the original coordinates, is a
difference of centers. In the other case a complete $v_i$-progression
in $X_i\subset A+E$ has only finitely many first coordinates modulo
one, so each $v_i$ has rational first coordinate. Multiply all $v_i$ by a
common positive integer $N$ clearing these denominators. The product
still annihilates $\mu_A$, and the finite coset cover refines to one
by occupied cosets of $NL\subset\Z\times\R$. Using this lattice in
Sections~\ref{sec:normal}--\ref{sec:round} keeps every site in those
cosets.
\end{proof}

\begin{cor}\label{cor:radius}
Suppose every point of the plane is within $R$ of $A$ and
$(A-A)\cap\overline B(0,2R+1)$ is finite. If $A$ tiles with $\Omega$,
then $\Omega$ admits a fully periodic tiling.
\end{cor}
\begin{proof}
Subdivide the segment joining two centers into steps of length at most
one. Choose a center within $R$ of each intermediate point. This
expresses every bounded displacement as a sum of boundedly many members
of the finite list, giving FLC.
\end{proof}

\section{One period and the transverse projection}\label{sec:period}

In fixed linear coordinates put
\[
 \Omega_x=\{y:(x,y)\in\Omega\},\qquad f(x)=|\Omega_x|,\qquad
 P=\{x:f(x)>0\},\qquad B=\pi(A).
\]
We use measurable representatives, ignoring null sets of exceptional
sections. Call $P$ the essential projection. The \emph{overlap graph}
on $B$ joins distinct $b,b'$ when
$|(b+P)\cap(b'+P)|>0$. For a component $C$ put
\[
              U_C=\bigcup_{b\in C}(b+P),\qquad
              A_C=A\cap(C\times\R).
\]
Since $B$ is countable, the $U_C$ partition the line up to null sets
and $F*\mu_{A_C}=\ind_{U_C\times\R}$. These definitions require no
periodicity.

\begin{mainthm}\label{thm:C}
Suppose $A$ has period $(0,1)$ and at least one of the following holds.
\begin{enumerate}
\item $B$ is uniformly discrete.
\item $f$ takes only finitely many values almost everywhere.
\end{enumerate}
Then $\Omega$ admits a tiling by a finite union of translates of
full-rank lattices, all with common period $(0,1)$. A fully periodic
tiling exists if the overlap graph is connected. More generally it
suffices that, for one component $C$, either
\begin{enumerate}
\item[\rm(a)] $U_C$ is bounded and tiles the line by a periodic set
of translations, or
\item[\rm(b)] $U_C$ is unbounded and finitely many translates of $U_C$
partition the line almost everywhere.
\end{enumerate}
\end{mainthm}

The period of an arbitrary singly periodic tiling can be normalized
as above. In the first conclusion the different lattices may have no
second independent period in common.

\subsection{Periodicity of the weighted projection}
For $b\in B$ let $n_b$ count the centers above $b$ modulo the vertical
period. Integrating over one period gives
\begin{equation}\label{weighted}
            f*\nu=1,\qquad \nu=\sum_{b\in B}n_b\delta_b .
\end{equation}
By planar separation $\sup_x\nu([x,x+1])<\infty$. In particular the
weights belong to a finite set of positive integers.

\begin{lemma}\label{lem:weighted}
Under either hypothesis of Theorem~\ref{thm:C}, $\nu$ is periodic.
\end{lemma}
\begin{proof}
If $B$ has FLC then its consecutive gaps belong to a finite set since
$B$ is relatively dense. Long identical blocks of gaps and weights
occur twice. Aligning their first points and applying
Lemma~\ref{lem:block} to \eqref{weighted} proves periodicity.

Suppose now that $B$ is uniformly discrete. We use the spectral argument
of Kolountzakis and Lagarias \cite[Theorems~3.1 and~4.2]{KL}, with
weights as in Kolountzakis and Wang \cite[proof of Lemma~3]{KW}.
Taking Fourier transforms of \eqref{weighted} in tempered distributions
gives
\[
        \supp\widehat\nu\subset\{0\}\cup\{\xi\in\R\mid\widehat f(\xi)=0\}.
\]
Since $f$ is compactly supported and $\widehat f(0)>0$,
Jensen's formula for the entire function of exponential type
$\widehat f$ bounds the number of real zeros in $[-R,R]$ by $O(R)$
for $R\ge1$.

At an isolated point of the spectrum a smooth cutoff leaves a
distribution supported at that point. Its inverse transform is a
polynomial times a character. Convolution of $\nu$ with the inverse
cutoff is bounded by translation boundedness, so the polynomial is
constant. The atom masses are uniformly bounded as well. Take a fixed
smooth compactly supported cutoff equal to one at zero and dilate it
to radius $\epsilon\le1$ about the isolated point. The absolute value
of its inverse transform is at most
$C\epsilon(1+\epsilon |x|)^{-2}$ with $C$ independent of the point
and the radius. Summing over unit intervals gives a uniform bound
on the isolated coefficient. Thus
$|\widehat\nu|([-R,R])=O(R)$.

The finite-weight form of Meyer's theorem in
\cite[Theorem~4.2]{KL} now puts $B$, up to a finite symmetric
difference, in the form of a finite union of complete arithmetic
progressions. Two incommensurable steps force arbitrarily close
distinct points even after finitely many deletions. Hence the steps
are commensurable. Adding finitely many exceptional points still leaves
a subset of finitely many cosets of one lattice, so $B$ has FLC.
The first paragraph applies.

Finally, suppose that $f$ is essentially finite-valued. On the rational
span of those values and $1$, approximate the inclusion on a basis by
a rational-valued linear map, keeping every positive value and $1$
positive. Clear denominators to obtain a $\Q$-linear map $\Lambda$
integral on the list. The sums in \eqref{weighted} are locally finite.
Applying $\Lambda$ pointwise yields
\[
                   (\Lambda\circ f)*\nu=\Lambda(1).
\]
The kernel is a nonzero compactly supported integer-valued function,
the level a positive integer, and the weights are unchanged.
Kolountzakis and Wang \cite[Lemma~3 and Theorem~1(i)]{KW} give
periodicity in this case.
\end{proof}

\subsection{A rigidity lemma for partitions}
We record both the circle and line versions. The latter is useful when
no common period is available.

\begin{lemma}\label{lem:rigid}
\begin{enumerate}
\item For a fixed finite list of positive-measure measurable subsets of
$\T$, there are only finitely many placements by translation that
partition $\T$ up to null sets, modulo simultaneous rotation.
\item For a fixed finite list of bounded positive-measure measurable
subsets of $\R$, the displacements between centers of distance at most
$D$ in tilings of the line form a finite set for every $D$. This holds
over all tilings using translates of members of the list.
\end{enumerate}
\end{lemma}

\begin{proof}
For the circle fix the first shift to be zero. The space of solutions
is compact by translation continuity in $L^1$. If distinct solutions
converge, absorb the limiting placements into the sets $E_j$ and
lift the small differences to real numbers $d_{j,n}$. Pass to a
subsequence such that
\[
       \frac{d_{j,n}}{\max_k |d_{k,n}|}\longrightarrow v_j
                           \quad\text{for every }j.
\]
Here $v_1=0$ and $\max_j|v_j|=1$. Subtract the two partition
identities, test against a smooth function and divide by the same
maximum. The difference quotients give
\[
                        \partial_y\sum_j v_j\ind_{E_j}=0.
\]
Hence the sum is constant. On each piece it equals $v_j$ almost
everywhere, so all $v_j$ coincide, a contradiction.

For the line choose $H$ so all prototiles lie in $[-H,H]$.
The number of centers in any interval of fixed length is uniformly
bounded, by disjointness, the bound $H$ and the least tile measure.
If infinitely many displacements occur, anchor one marked center at
zero and choose a sequence of distinct second displacements in $[-D,D]$
converging to a limit. Fix the two types along a subsequence. For
$R>D+H+2$ retain all centers in $[-R-H,R+H]$. Fix the size and types
of this finite list and pass to limits of all its positions, keeping
both marked pieces. The limiting translates partition $(-R,R)$ by
local $L^1$ convergence. Different types may have coincident centers.

Choose $D+H<r<R$ avoiding the finitely many distances from zero to
the essential closed supports of these limiting pieces. Every such
support meeting $[-r,r]$ then gives a piece of positive measure in
$I=(-r,r)$. All other pieces eventually have zero measure in $I$.
Use the maximum
displacement from the limit among just the participating pieces. It
is nonzero after omitting at most one term of the sequence, since the
second marked center varies. The same test with compactly supported
smooth functions in $I$ again forces all limiting velocities to be
equal. The anchored zero and the unit maximum contradict this.
\end{proof}

\begin{cor}\label{cor:line}
Every complement of a bounded measurable tile of the line is periodic.
\end{cor}
\begin{proof}
Lemma~\ref{lem:rigid} gives a finite gap alphabet. Repeated long blocks
and Lemma~\ref{lem:block} give a period.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $p>0$ be a period of $\nu$ from Lemma~\ref{lem:weighted}.
Translation by $p$ acts on the graph, with finitely many vertex orbits
and therefore finitely many component orbits. A component with trivial
stabilizer contains at most one vertex per vertex orbit and is finite.
Any other component $C$ has a period $p_C$ that is a positive multiple
of $p$, with finitely many vertex orbits modulo $p_C$. The same is true
of its edges since $P$ is bounded.

We claim that $A_C$ has FLC. For finite $C$ this follows from the
vertical period. For infinite $C$ choose one edge $(b,b')$ in each
edge orbit. Choose a transverse slice $x$ in its positive overlap
on which the section identity holds, also at every $x+np_C$,
$n\in\Z$. This is possible by Fubini and countability. We can also
exclude the null intersections with regions of other components.
At these slices the list of positive vertical sections is the same,
with each section repeated according to the corresponding $n_b$.
Indeed $C$ and its weights are invariant by $p_C$.
Each section folds modulo one without positive-measure self-overlap
by level one and the given vertical period. The folded sections,
translated by the center phases, partition $\T$.

By Lemma~\ref{lem:rigid}(1) only finitely many phase differences occur
between centers over the endpoints of any translate of this edge.
Choosing a generic slice for each vertex orbit gives the analogous
assertion within a vertex. For any bound on transverse distance there
are only finitely many pairs of vertices up to $p_C$ in that range.
Choose one connecting path for each pair. Along the translated paths
the phase differences belong to finite sums of finite sets. Bounded
vertical differences have only finitely many lifts of these phases.
This proves the claim.

Apply Lemma~\ref{lem:strip} to each infinite component with target
$U_C\times\R$ and step $p_C$. There are only finitely many infinite
components, since each has finite orbit. For each orbit of finite
components repeat one component by $(p,0)$, retaining all its vertical
phases. These repetitions cover precisely the regions in its orbit.
The resulting tiling is a finite union of fully periodic pieces, all
with the given vertical period.

When the graph is connected the single piece suffices. For bounded
$U_C$ the component is finite and we may repeat it by any periodic
complement of $U_C$. For unbounded $U_C$ the component is infinite,
and any tiling of the line by $U_C$ uses only finitely many translates,
by integrating over a period $p_C$ of $U_C$. Use these same translates
of the fully periodic replacement of $A_C$. They preserve both periods.
\end{proof}

\section{An interval projection without a prescribed period}\label{sec:interval}

\begin{mainthm}\label{thm:D}
Suppose in some invertible linear coordinates $P$ agrees almost
everywhere with an interval of length $h$ and $\Omega$ has a complement
$A$ with $B=\pi(A)$ of finite local complexity. Then $\Omega$ has a
fully periodic complement. If $B\subset\Z$ and $h\in\Z$, the new
complement can be chosen in $\Z\times\R$.
\end{mainthm}

\subsection{A split in a limit tiling}

\begin{lemma}\label{lem:split}
If $B$ has FLC and $A$ does not, there is a limit $A_*$ of translates
$A-a_n$, $a_n\in A$, whose overlap graph is disconnected. Moreover
$B_*=\pi(A_*)$ satisfies $B_*\subset B-B$ and
$B_*-B_*\subset B-B$.
\end{lemma}

\begin{proof}
Choose pairs of centers at bounded, pairwise distinct displacements,
and translate the first center $a_n$ in each pair to the origin.
FLC of $B$ lets us fix the horizontal displacement along a subsequence.
Take a local limit retaining both marked centers, passing also to a
limit of the vertical displacements. This is a tiling by the compactness
argument of Section~\ref{sec:hull}. All point coordinates projected
from these translates lie in the locally finite set $B-B$. Thus every
limit point has representatives with \emph{exactly} its first coordinate
eventually. This proves both inclusions, and in particular $B_*$ is
uniformly discrete.

Consider two limit centers whose translated essential projections have
positive overlap. Choose a common slice $x$ in the overlap, generic
for the sequence and the limit. At this slice all tilings of the
vertical line use one finite list of positive-measure prototiles.
Indeed the possible horizontal coordinates belong to the bounded
part of $B-B$ that can contribute at $x$. Zero-measure sections
can be discarded. The two centers in question contribute positive
sections. By Lemma~\ref{lem:rigid}(2) the vertical difference of their
representatives takes only finitely many values, so is eventually
equal to its limit.

This also applies to centers with the same first coordinate. Along
a finite path of overlaps we obtain eventual equality for the total
difference by choosing a representative center at each intermediate
vertex. If the two marked centers belonged to the same component,
their vertical displacement would therefore be eventually constant.
This contradicts its choice.
\end{proof}

\subsection{The first column of a one-sided tiling}
The next lemma does not require an interval projection. This will
matter when several components interlace.

\begin{lemma}\label{lem:first}
Assume $\Omega$ is essentially contained in $[0,H]\times[-H,H]$.
Suppose translates centered at a uniformly separated set $A^+$ tile
$U\times\R$ almost everywhere, with $U\subset[0,\infty)$ measurable.
Assume $B^+=\pi(A^+)$ is uniformly discrete with minimum zero. Write
$\nu_b$ for the counting measure of the vertical coordinates above
$b\in B^+$. Then
\begin{equation}\label{firstcolumn}
          F(x,\cdot)*\nu_0=1\quad\text{almost everywhere on }\R
                         \quad\text{for almost every }x\in P .
\end{equation}
In particular $\nu_0$ is periodic.
\end{lemma}

\begin{proof}
For $s>0$ put
\[
    g_s(y)=\int_{\R}e^{-sx}F(x,y)\dd x,\qquad
    R_s=\sum_{b\in B^+}e^{-sb}\nu_b .
\]
The measures $\nu_b$ have a common bound on their masses on unit
intervals. Taking a Laplace transform in $x$ and using Tonelli gives
\begin{equation}\label{laplace}
                g_s*R_s=\int_U e^{-sx}\dd x
\end{equation}
as an identity on the vertical line. The right side is a scalar,
equal to $1/s$ in the half-plane case.

Fix $t>0$ and $\eta\ne0$ with $\widehat g_t(\eta)\ne0$. Joint
continuity gives a neighborhood $V$ of $\eta$ away from zero on which
$\widehat g_s$ is nonzero for $s$ near $t$. By \eqref{laplace},
$\widehat R_s$ vanishes on $V$ for such real $s$. For any test
function $\phi\in C_c^\infty(V)$ the series
\[
       \langle\widehat R_s,\phi\rangle
       =\sum_{b\in B^+}e^{-sb}\langle\widehat{\nu_b},\phi\rangle
\]
is locally normally convergent for $\Re s>0$. Indeed the pairings are
uniformly bounded by the rapid decay of the Fourier transform of $\phi$,
and $B^+$ is uniformly discrete. The identity theorem extends the
vanishing to this half-plane. Sending real $s$ to infinity leaves
only $b=0$. Hence for every $t>0$,
\begin{equation}\label{spectrum}
         \supp\widehat{\nu_0}\subset
            \{0\}\cup\{\eta\in\R\mid\widehat g_t(\eta)=0\}.
\end{equation}

Each $g_t$ is nonzero and compactly supported in $L^1$, so the set on
the right is locally finite. As in Lemma~\ref{lem:weighted}, localizing
at a point of the spectrum and using translation boundedness rules out
derivatives of point masses. Multiplication by $\widehat g_t$ now
kills every atom away from zero. Thus $g_t*\nu_0$ is constant for
every $t>0$.

Put $G(x,y)=(F(x,\cdot)*\nu_0)(y)$. For any smooth compactly
supported $\psi$ on the line the function
$x\mapsto\int G(x,y)\psi'(y)\dd y$ has compact support and vanishing
Laplace transform for every $t>0$. Uniqueness of the Laplace transform
gives zero almost everywhere. Taking a countable dense family of tests
on each bounded interval gives $\partial_y G(x,\cdot)=0$ for almost
every $x$. For such $x$ the constant value is zero or one, since
the first column is a subpacking. It is one for almost every $x\in P$,
as $\nu_0$ has an atom and $|\Omega_x|>0$ there. This proves
\eqref{firstcolumn}. Choosing one such section and applying
Corollary~\ref{cor:line} gives periodicity of $\nu_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
If $A$ has FLC, use Theorem~\ref{thm:A} and Corollary~\ref{cor:int}.
Otherwise apply Lemma~\ref{lem:split}. The intervals of length $h$
starting at the points of $B_*$ plus the left endpoint of $P$ cover
almost everywhere. Consecutive gaps of $B_*$ are at most $h$. If
all were strictly shorter, consecutive vertices would be adjacent,
contrary to disconnection. A gap of length $h$ separates the tiling
into two half-plane tilings up to null sets.

Translate the tile horizontally so $P=(0,h)$ modulo null sets, and
translate the configuration on the right so that its first column has
coordinate zero. The resulting target is the right half-plane.
Translation of the tile alone merely translates the tiled region, so
the center differences have not changed. The projection is uniformly
discrete by $B_*-B_*\subset B-B$. Lemma~\ref{lem:first} gives a
single periodic column tiling $(0,h)\times\R$. Copy it at all
horizontal positions in $h\Z$. The same complement works for the
original tile since its translates cover the whole plane. The first
coordinates are integral if $h\in\Z$.
\end{proof}

\begin{cor}\label{cor:axis}
A tileable axis-parallel polygonal set whose two essential coordinate
projections are intervals admits a fully periodic tiling.
\end{cor}
\begin{proof}
By \cite[Theorems~1.1, 1.2 and the proof of Theorem~12.2]{Axis},
either there is already a fully periodic tiling or, after interchanging
the axes if needed, one can obtain a tiling with a vertical period.
It is the decomposition in Theorem~1.2 and the construction in the proof
of Theorem~12.2 there that give the direction of the common period.
Normalize this period to one. The section-length function is piecewise
constant with finitely many values, so Lemma~\ref{lem:weighted} makes
the transverse projection periodic and hence FLC.
Theorem~\ref{thm:D} applies.
\end{proof}

\subsection{Columns with arbitrary measurable sections}
For a finite nonempty $S\subset\Z$ consider
\begin{equation}\label{columns}
           \Omega=\bigcup_{j\in S}[j,j+1)\times E_j ,
\end{equation}
where every $E_j\subset\R$ is bounded, measurable and of positive
measure. A common invertible affine change of coordinates is harmless.

\begin{lemma}\label{lem:snap}
If \eqref{columns} tiles by real translations, it tiles with a
complement in $\Z\times\R$.
\end{lemma}
\begin{proof}
Choose $t\in[0,1)$ such that all vertical slices at $n+t$, $n\in\Z$,
satisfy the tiling identity. Replace every center $(a,y)$ by
$(\lceil a-t\rceil,y)$. Since
\[
                 \lfloor n+t-a\rfloor=n-\lceil a-t\rceil ,
\]
the old section at $n+t$ is now used throughout $[n,n+1)$, taking
$E_j=\varnothing$ outside $S$. This first gives a tiling counted with
multiplicities. Duplicate centers are impossible by positive area and
level one.
\end{proof}

\begin{cor}\label{cor:columns}
If $S$ is an arithmetic progression, including a singleton, then
tileability of \eqref{columns} implies full periodic tileability.
The new first coordinates can be taken integral.
\end{cor}
\begin{proof}
For $S=\{0,\ldots,d-1\}$ use Lemma~\ref{lem:snap} and
Theorem~\ref{thm:D} with $h=d$. More generally, after translation
suppose $S=sS_0$ with $s\in\Z_{>0}$. In the tiling from
Lemma~\ref{lem:snap}, restrict the output columns to indices $sn$.
Only centers of first coordinate $sm$ contribute. Replacing the indices
$sn,sm,sj$ by $n,m,j$ gives a tiling for $S_0$ with sections $E_{sj}$.
Conversely, given a fully periodic complement in $\Z\times\R$ for
this reduced tile, multiply its first coordinates by $s$ and add copies
at offsets $0,1,\ldots,s-1$ in that coordinate. Each residue class of
output columns now satisfies its own tiling identity. The two periods
are carried by the linear map $(x,y)\mapsto(sx,y)$ and are common to
all the copies. Taking $S_0$ consecutive proves the assertion.
\end{proof}

For instance let $E$ be the Smith--Volterra set in $[0,1)$, removing
$2^{j-1}$ middle gaps of length $4^{-j}$ at stage $j$. Its measure
is $1/2$. The adjacent sections $E$ and $[0,1)\setminus E$ give a
tiling by $\Z^2$ since their indicators sum to one on the circle.
Corollary~\ref{cor:columns} applies just as well to a tileable pair
of sections with no such complementarity.

\section{Gaps between columns}\label{sec:gaps}

Translate the indices in \eqref{columns} so that $\min S=0$, and assume
$D=\max S>0$ and $\gcd S=1$. A common divisor can be removed for
periodic existence as in the proof of Corollary~\ref{cor:columns}.
Write
\[
             \ell_j=|E_j|,\qquad W(z)=\sum_{j\in S}\ell_j z^j.
\]
Let $M$ be the least common multiple of the orders of the roots of
unity among the zeros of $W$, with $M=1$ for the empty list.
For a nonnegative sequence $p$ let $\mathcal G(p)$ be the graph on
$\{n\in\Z:p_n>0\}$ with nonzero differences in $S-S$ as edges.

\begin{mainthm}\label{thm:E}
Assume the sections $E_j$ have no common one-dimensional tiling
complement. Suppose that $\mathcal G(p)$ is connected for every
nonnegative $M$-periodic solution of
\begin{equation}\label{lengths}
                      \sum_{j\in S}\ell_j p_{n-j}=1
                                      \qquad(n\in\Z).
\end{equation}
Then every tiling by \eqref{columns} with integral first coordinates
has FLC. In particular, if $\Omega$ tiles by any real translations,
it admits a fully periodic tiling with integral first coordinates.
\end{mainthm}

Discrete Fourier expansion of any periodic solution of \eqref{lengths}
shows that its nonconstant frequencies $\lambda$ satisfy
$W(\lambda^{-1})=0$. Hence its least period divides $M$. When $W$
has no root of unity as a zero, the only periodic solution is the
positive constant $1/W(1)$. Its graph is connected since $0\in S$
and $\gcd S=1$.

\begin{proof}
Suppose a tiling with integral first coordinates fails FLC.
Lemma~\ref{lem:split} gives a limit tiling with disconnected overlap
graph on a set $B_*\subset\Z$. Two distinct occupied indices are
adjacent exactly when their difference belongs to $S-S$, by the
unit widths of the columns.

\emph{Each component is unbounded in both directions.}
If a component were bounded below, translate its first vertex to zero.
It tiles a region $U_C\times\R$ as in Section~\ref{sec:period} and
Lemma~\ref{lem:first} applies. The first column would give a common
complement to every $E_j$, since each is used on a set of positive
width. For a component bounded above, apply $(x,y)\mapsto(-x,y)$
and translate the reflected tile horizontally so its leftmost
section begins at zero. This yields the same contradiction.

\emph{Vertical densities.}
Let $\nu_n$ count the vertical positions above $n$ in the limit,
setting $\nu_n=0$ outside $B_*$. By separation and a diagonal
subsequence we may take $L_k\to\infty$ with
\[
          d_n=\lim_{k\to\infty}\frac{\nu_n([-L_k,L_k])}{2L_k}
                       \qquad(n\in\Z).
\]
The resulting sequence is bounded, nonnegative, and $d_n>0$ implies
$n\in B_*$. Integrate $\sum_j\ind_{E_j}*\nu_{n-j}=1$ over
$[-L_k,L_k]$. Replacing the integral for $j$ by
$\ell_j\nu_{n-j}([-L_k,L_k])$ incurs only a bounded endpoint error
by the fixed support bound and separation. Thus $d$ solves
\eqref{lengths}.

Subtract the constant solution. Since $\ell_0\ell_D\ne0$, the remaining
recurrence has an invertible companion matrix. The orbit of the
vector of $D$ successive values is bounded in both time directions.
The Jordan form leaves only eigenvectors for eigenvalues of modulus
one. Consequently
\begin{equation}\label{density}
          d_n=\frac1{W(1)}+\sum_\lambda c_\lambda\lambda^n,\qquad
               |\lambda|=1,\quad W(\lambda^{-1})=0 .
\end{equation}
Keep the constant and the roots of unity in \eqref{density} to form
$p_n$. Equivalently $p_n$ is the Ces\`aro mean of $d_{n+kM}$ over
$k\ge0$. It is a nonnegative $M$-periodic solution of \eqref{lengths}.

\emph{Simultaneous occupation.}
For each finite $I\subset\Z$ there is an $a\in M\Z$ such that
\begin{equation}\label{occupation}
                n\in I,\quad p_n>0\quad\Longrightarrow\quad n+a\in B_*.
\end{equation}
If there are no remaining terms in \eqref{density} one can take $a=0$.
Otherwise let $g=(\lambda^M)_\lambda$ over the remaining, nontorsion
frequencies and let $H$ be the closed subgroup generated by $g$ in
the product of unit circles. Its identity component $H_0$ is a torus
of finite index $r$. The $r$th power map sends $H$ into $H_0$ and
maps the torus $H_0$ onto itself. Hence the powers of $g^r$ are dense
in $H_0$. Every coordinate restricts to a nontrivial character there,
since $\lambda^{Mr}\ne1$.

For each $n$ the trigonometric polynomial on $H_0$ given by
\[
                         p_n+\sum_\lambda c_\lambda\lambda^n z_\lambda
\]
is real and nonnegative by density, since on $g^{rk}$ it equals
$d_{n+Mrk}$. Its normalized Haar integral is $p_n$. When $p_n>0$
its positive locus is dense and open by real analyticity on the
connected torus. Finitely many such loci have a common point in the
dense orbit. This proves \eqref{occupation} with $a=Mrk$.

\emph{Connecting the components.}
For $0\le n<D$ choose $j_n\in S$ with $p_{n-j_n}>0$ using
\eqref{lengths}. By hypothesis the finitely many selected indices
can be joined by finitely many paths in $\mathcal G(p)$. Use
\eqref{occupation} on the union of the paths and their endpoints.
After translation by $a$ they all belong to one component of $B_*$.
Every occupied $a+n$ in $[a,a+D-1]$ is equal or adjacent to
$a+n-j_n$, since $j_n=j_n-0\in S-S$. Thus only one component
meets this interval. Yet every component unbounded in both directions
meets each interval of $D$ successive integers, since an edge has
length at most $D$. This contradicts disconnection.

The asserted FLC follows. For an arbitrary tiling apply
Lemma~\ref{lem:snap} first, then Corollary~\ref{cor:int}.
\end{proof}

\begin{cor}\label{cor:generic}
If the lengths are not all equal and $W$ has no root of unity as a
zero, tileability implies full periodic tileability. For any fixed
nonempty finite column support the implication holds for almost every
positive length vector, uniformly over the measurable sections with
those lengths.
\end{cor}
\begin{proof}
A common complement $V$ to all sections would satisfy
$|V\cap[-L,L]|/(2L)\to1/\ell_j$ for each $j$, by the endpoint
estimate in the proof of Theorem~\ref{thm:E}. Thus unequal lengths
exclude such a complement. For a support of size at least two,
equality of all lengths and the equations $W(\zeta)=0$ for roots
of unity $\zeta$ exclude only a countable union of proper real
linear subspaces. If one divides the support indices by a common
divisor $s$, the original polynomial is the reduced one evaluated
at $z^s$, so the root-of-unity test is unchanged. Use
Theorem~\ref{thm:E} and the residue construction of
Corollary~\ref{cor:columns}. A singleton is covered by the same
corollary.
\end{proof}

This measure statement concerns an implication. It gives no estimate
of the set of length vectors for which a tile exists.
For unequal lengths on normalized support, a counterexample would
require a nonnegative periodic solution with disconnected positive
support graph.

\begin{example}\label{ex:gaps}
Take $S=\{0,1,3,4\}$ with successive lengths $2,1,1,2$.
All four zeros of $W$ are on the unit circle. Indeed, for
$t=z+z^{-1}$,
\[
                    z^{-2}W(z)=2t^2+t-4 .
\]
Both roots $(-1\pm\sqrt{33})/4$ are in $(-2,2)$. Neither is an
algebraic integer, since the discriminant is nonsquare and the monic
minimal polynomial has a coefficient $1/2$. A root of unity would
give an algebraic integer $t$. Thus Corollary~\ref{cor:generic}
applies. Taking the sections to be consecutive intervals partitioning
$[0,6)$ in the indicated lengths gives an actual tiling by
$\Z\times6\Z$.
\end{example}

\section{Three incompatible shears}\label{sec:shears}

For the square, arbitrary sliding of vertical columns is possible.
For example the complement $\{(n,m+n^2a):m,n\in\Z\}$ for irrational
$a$ has infinitely many adjacent differences $(1,\{(2n+1)a\})$,
although its differences lie in a group of rank three. Any period
with horizontal component $k$ would have $k\in\Z$ and $2ka\in\Z$
by comparison of neighboring columns, so $k=0$.

The following example exhibits the same loss of FLC for a tile that
cannot tile a column in either coordinate direction. By a vertical
column tiling we mean a tiling of $P\times\R$ using vertical translates
of $\Omega$ alone, and similarly after exchanging the axes.
Balko et al.\ \cite[Theorem~5, Remark~6 and Appendix~A]{Bolzano}
constructed two incompatible shear rates and raised the problem
of finding three rates with pairwise irrational differences.
In their construction, the sections at $0,2,4$ on the circle are
$[\epsilon,2\epsilon)$, $[2\epsilon,1)$ and $[0,\epsilon)$,
$0<\epsilon<1/3$ irrational. The centers on the even columns have
constant phase and those on the odd columns advance by $1-\epsilon$
per two columns. We use a circle partition admitting three rates at
once.

\begin{prop}\label{prop:shears}
There is a tile of area three consisting of eighteen half-open
rectangles with the following properties.
\begin{enumerate}
\item It admits a tiling $T=T_0\sqcup T_+\sqcup T_-$ in which each
$T_i$ is a finite union of translates of
$\Z(0,1)+\Z(39,\sigma_i)$, and all pairwise differences of the
$\sigma_i$ are irrational.
\item $T$ has no period with nonzero horizontal component and fails
FLC. None of the three regions tiled by the $T_i$ can tile the plane
by translates of that whole region.
\item The tile has no vertical or horizontal column tiling. It has a
fully periodic tiling by $3\Z\times\Z$.
\end{enumerate}
\end{prop}

\begin{proof}
Fix an irrational $a$ with $1/3<a<2/5$. In $\T$, represented by
$[0,1)$, take
\[
\begin{array}{c|l}
 j&S_j\\ \hline
 0 &[0,1-2a)\\
 1 &[2-3a,1)\\
 2 &[1-a,2a)\\
 3 &[a,1-a)\ \cup\ [2a,2-3a)\\
 4 &[1-2a,a).
\end{array}
\]
The endpoints satisfy $0<1-2a<a<1-a<2a<2-3a<1$.
For each $\sigma\in\{0,a,-a\}$ the sets $S_j-j\sigma$ partition
$\T$. To see this write $Y=\tau_a$, $A_j=\ind_{S_j}$ and let $Z$
be a formal variable commuting with $Y$. Then
\begin{equation}\label{shearid}
 \sum_{j=0}^4 Z^j A_j
   =(1-Z)(1-YZ)(1-Y^{-1}Z)(A_0-ZA_4)
                        +(Z-Z^2+Z^3)\ind_{\T}.
\end{equation}
Indeed, writing $U=I+Y+Y^{-1}$, the three middle coefficients on
the right are $\ind_{\T}-UA_0-A_4$, $U(A_0+A_4)-\ind_{\T}$ and
$\ind_{\T}-A_0-UA_4$. The first and last equal $A_1,A_3$ by the
displayed endpoints. For the middle one, the three translates of
$[0,a)$ are $[0,a),[a,2a),[1-a,1)$, with excess precisely on $S_2$.
Substitute $Z=\tau_{-\sigma}$ in \eqref{shearid}. One factor vanishes
and the remaining constant is one.

Take $M=39$, $R=\{0,1,5\}$ and $J=\{0,3,\ldots,36\}$. Each residue
modulo $M$ is uniquely $r+t$ with $r\in R,t\in J$ since $R$ represents
the three residues modulo three. Split $J$ in increasing order into
$J_0,J_+,J_-$ of sizes $2,4,7$ and put
$(\sigma_0,\sigma_+,\sigma_-)=(0,a,-a)$. Set $e_{0,5}=1$ and all
other $e_{jr}=0$. Define
\begin{align}
 \Omega&=\bigcup_{\substack{0\le j\le4\\r\in R}}
       [Mj+r,Mj+r+1)\times(S_j+e_{jr}),\label{shape}\\
 T_i&=\{(t+Mn,m+n\sigma_i):t\in J_i,\ m,n\in\Z\}.\label{shearset}
\end{align}
There are six section intervals for each $r$, of total length one.
The rectangles are disjoint and the area is three.

For an output column $x\in\Z$ write $x=r+t+Mk$ uniquely as above.
If $t\in J_i$ the section $S_j$ contributes with vertical phase
$(k-j)\sigma_i$, since the lift $e_{jr}$ is integral. The circle
partition proves coverage at level one. Each $T_i$ covers all vertical
strips with horizontal indices $R+J_i$ modulo $39$. The three masks
have $6,12,21$ unit columns per period. Integrating a putative tiling
by one such region over a horizontal period would give respectively
$39/6,39/12,39/21$ translates. None is an integer.

The first coordinates of $T$ are $3\Z$. A period with nonzero
horizontal component would, after multiplication by $39$, give a
period $(39h,v)$ with $0\ne h\in\Z$. The residues of $J_0$ force
$v\in\Z$, while those of $J_+$ force $v-ha\in\Z$. This is impossible.
The residues $0$ and $6$ give differences $(6,\{na\})$ for every
integer $n$, excluding FLC.

A vertical column tiling would give the same line complement to the
positive sections, forcing equal lengths. But $|S_0|=1-2a$ differs
from $|S_4|=3a-1$. The lift of $S_0$ at $r=5$ makes the positive
horizontal lengths $2$ on $S_0$, $1$ on $1+S_0$ and $3$ on the
remainder of $[0,1)$. Thus a horizontal column tiling is also
impossible. Finally, for each output residue modulo three there is
a unique $r$. The unshifted sections partition the circle and the
lifts are integral, giving the complement $3\Z\times\Z$.
\end{proof}

The three rates have pairwise irrational differences but are rationally
dependent. The displayed decomposition need not be unique. In fact the
overlap graph for $T$ has thirteen components. Its vertices are $3\Z$,
and the column support of \eqref{shape} is $S=R+39\{0,1,2,3,4\}$.
Since the elements of $R$ are distinct modulo three,
$(S-S)\cap3\Z$ consists of multiples of $39$ and includes $39$.
The components are exactly $t+39\Z$ for $t\in J$, and their regions
have masks $t+R$ modulo $39$. Thus one can repeat a single component
even though none of the three larger regions tiles by itself.

The length polynomial has the factor $1+z+z^5$, which vanishes at a
primitive cube root of unity. The solution $p=\ind_{3\Z}$ of
\eqref{lengths} has the same disconnected graph. This shows that
disconnection in the length test is compatible with the existence of
a lattice tiling. The same formulas
at $a=5/14$ give the tiling \eqref{shearset} a horizontal period
$14M=546$. That period fails at $a=\sqrt2/4$. Rational approximation
of the tile alone gives no uniform control of the periods.

\subsection{Finite displacements in planar encodings}
The construction of \cite[Sections~6--7]{ThreeDim} passes through a
single tile in $\Z^2\times(\Z/Q\Z)$, $Q>1$, and uses a third free
coordinate. A surjection from a rank-two lattice onto this group
would give a surjection $\mathbb F_p^2\to\mathbb F_p^3$ on quotienting
by $p$ for any prime $p\mid Q$. Nor does placing $c\in\Z/Q\Z$ at
$c/Q$ on a real coordinate define an additive map, since wraparound
changes the integer address by one.

There is also an obstruction independent of additivity. Suppose a
system with solutions but no fully periodic solution is encoded by
one bounded measurable planar tile. If a forward construction gives
even one genuine tiling with finitely many neighboring displacements
as in Corollary~\ref{cor:radius}, there cannot be a reverse construction
taking \emph{every} fully periodic tiling to a fully periodic solution.
Indeed Theorem~\ref{thm:A} supplies such a tiling. This applies in
particular to finitely many real offsets from a common lattice.
Encodings in which every tiling has infinite local complexity lie
outside this argument.

For a disconnected essential projection the split in
Lemma~\ref{lem:split} need not give a half-plane. Components may
interlace and have no first column, as in \eqref{shearset}.
Theorem~\ref{thm:E} excludes this obstruction for generic lengths
on a fixed column grid. For a general tile there is also the earlier
question of finding a tiling whose projection in some direction has
finite local complexity.

\clearpage
\subsection*{Code Availability}
The accompanying file \texttt{verify\_certificates.py} checks finite
instances of the algebraic identities and the examples, including
the two tilings of \eqref{shape}, by exact arithmetic. The proofs
do not depend on computation.

\subsection*{Use of generative AI}
Generative AI was used in developing and checking the arguments,
drafting the manuscript and preparing the verification code.
The author takes full responsibility for the mathematical claims,
the exposition and the code.


\begin{thebibliography}{99}

\bibitem{Bolzano}
M. Balko, J. Greb\'{\i}k, P. Hub\'a\v{c}ek, M. Kouteck\'y,
M. Kripner, V. Rozho\v{n}, R. \v{S}\'amal and A. Z\'ame\v{c}n\'{\i}k,
\emph{Bolzano: Case studies in LLM-assisted mathematical research},
\href{https://arxiv.org/abs/2604.16989v2}{arXiv:2604.16989v2} (2026).

\bibitem{Bh}
S. Bhattacharya,
\emph{Periodicity and decidability of tilings of $\Z^2$},
\href{https://doi.org/10.1353/ajm.2020.0006}{Amer. J. Math.
\textbf{142} (2020), 255--266}.

\bibitem{Rational}
J. de Dios Pont, J. Greb\'{\i}k, R. Greenfeld and J. Madrid,
\emph{Periodicity and decidability of translational tilings by rational
polygonal sets},
\href{https://doi.org/10.1016/j.exmath.2024.125620}{Expo. Math.
\textbf{44} (2026), Paper No.~125620}.

\bibitem{Axis}
J. de Dios Pont, J. Greb\'{\i}k, R. Greenfeld and J. Madrid,
\emph{Translational tilings by axis-parallel polygonal sets},
\href{https://arxiv.org/abs/2610.15785v1}{arXiv:2610.15785v1} (2026).

\bibitem{GTdiscrete}
R. Greenfeld and T. Tao,
\emph{The structure of translational tilings in $\Z^d$},
\href{https://doi.org/10.19086/da.28324}{Discrete Anal. (2021),
Paper No.~16, 28 pp.}

\bibitem{GTcounter}
R. Greenfeld and T. Tao,
\emph{A counterexample to the periodic tiling conjecture},
\href{https://doi.org/10.4007/annals.2024.200.1.5}{Ann. of Math. (2)
\textbf{200} (2024), 301--363}.
\href{https://arxiv.org/abs/2211.15847v3}{arXiv:2211.15847v3}.

\bibitem{GTvariants}
R. Greenfeld and T. Tao,
\emph{Some variants of the periodic tiling conjecture},
\href{https://arxiv.org/abs/2505.06757v1}{arXiv:2505.06757v1} (2025).

\bibitem{KS}
J. Kari and M. Szabados,
\emph{An algebraic geometric approach to Nivat's conjecture},
\href{https://doi.org/10.1016/j.ic.2019.104481}{Inform. and Comput.
\textbf{271} (2020), Paper No.~104481}.

\bibitem{Kenyon}
R. Kenyon,
\emph{Rigidity of planar tilings},
\href{https://doi.org/10.1007/BF01231905}{Invent. Math.
\textbf{107} (1992), 637--651}.

\bibitem{KenyonErr}
R. Kenyon,
\emph{Erratum: Rigidity of planar tilings},
\href{https://doi.org/10.1007/BF01232432}{Invent. Math.
\textbf{112} (1993), 223}.

\bibitem{KL}
M. N. Kolountzakis and J. C. Lagarias,
\emph{Structure of tilings of the line by a function},
\href{https://doi.org/10.1215/S0012-7094-96-08227-7}{Duke Math. J.
\textbf{82} (1996), 653--678}.

\bibitem{KW}
M. N. Kolountzakis and Y. Wang,
\emph{The structure of multiplicative tilings of the real line},
\href{https://doi.org/10.1007/s00041-018-9608-4}{J. Fourier Anal.
Appl. \textbf{25} (2019), 1248--1265}.

\bibitem{LW}
J. C. Lagarias and Y. Wang,
\emph{Tiling the line with translates of one tile},
\href{https://doi.org/10.1007/s002220050056}{Invent. Math.
\textbf{124} (1996), 341--365}.

\bibitem{ThreeDim}
OpenAI,
\emph{A translational tile with no fully periodic tiling in dimension
three},
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/A-translational-tile-with-no-fully-periodic-tiling-in-dimension-three-September-23-2026/paper.pdf}{preprint, September 23, 2026}.

\end{thebibliography}
\end{document}